\documentclass[11pt,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,tabularx,microtype,tikz}
\usepackage[margin=1.04in]{geometry}
\definecolor{deep}{HTML}{143D52}
\definecolor{sea}{HTML}{087976}
\usepackage[colorlinks=true,linkcolor=deep,citecolor=sea,urlcolor=sea]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\A}{\mathbb A}
\allowdisplaybreaks
\title[The branch of the period-57 cyclic norm]{Rational branch hypersurfaces of cyclic norms and the fixed period-57 map}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{29 December 2026}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Rational branch hypersurfaces of cyclic norms and the fixed period-57 map}}
\begin{document}
\begin{abstract}
For a quadratic coefficient map on ternary sextics arising at range seven and period 57 we determine the entire divisorial ramification. For each nonzero forcing parameter the Jacobian is reduced and irreducible. The ramification and branch hypersurfaces are rational and the map between them is generically a double cover along their rulings. The residual component of the ordered fibre square is rational. The projective branch has degree $1\,879\,048\,192$ and dual defect one. The geometric and arithmetic groups on the $2^{28}$ sheets are $W(D_{2^{27}})$. The geometry persists for a Zariski open set of linear perturbations preserving the sign involution. For every range $p\ge2$ and period $M\ge2p+3$ with general fixed boundary we prove rationality of every branch component and give its degree and dual defect in terms of missing parity classes. We also determine the group generated by transitive labelled exchanges of regular blocks for any finite deck group on at least three blocks.
\end{abstract}
\maketitle
\tableofcontents

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}lXr@{}}\toprule
Map & Conclusion & Location\\\midrule
Fixed nonzero parameter & One ramification component and exactly two folds over a general branch value & \ref{thm:m57}\\
Projective closure & Rational parametrizations, degree and Gauss fibres & \S\ref{geom}\\
Linear perturbations & A common open set and the arithmetic group & \ref{open}\\
General cycle boundary & All branch components and the ordered fibre square & \ref{range}\\
General finite deck group & Exchange generators and intermediate fields & \ref{thm:nonabelian}, \S\ref{fields}\\\bottomrule
\end{tabularx}
\end{center}
The general classification of sign actions in \cite{chains} gives the generic physical group in this example. Here we keep the boundary coefficients fixed. The degree of the branch and the number of ramification components require information about this particular polynomial map. Section~\ref{physical} explains the passage to physical amplitudes. The all-range extension in Section~\ref{allcycles} uses the joint action and pencil tests of the companion paper.

\section{The coefficient map}
Let \(S=\Q[X,Y,Z]\), take \(A_1,A_2,A_3\in S_2\), \(w\in S_3\), and extend scalars as needed. In the 28 coefficient coordinates put
\[
\begin{split}
 F_\beta(A_1,A_2,A_3,w)
 ={}&w^2+XZ A_1^2+XY A_2^2+YZ A_3^2\\
 &-2(X^4A_1+\beta Y^4A_2+Z^4A_3)\in S_6 .
\end{split}                                               \tag{1}
\]
The involution is \(\tau(A,w)=(A,-w)\).

\begin{theorem}\label{thm:m57}
For every fixed \(\beta\in\C^\times\), the Jacobian divisor of (1) is
geometrically irreducible and reduced. A general branch value has exactly
two critical preimages, exchanged by \(\tau\), and each has ramification
index two. The exact geometric group is
\[
 \boxed{G(2,2,2^{27})=
 W(D_{134217728})=
 (\mathbb Z/2)^{134217727}\rtimes S_{134217728}}
                                                               \tag{2}
\]
on \(2^{28}=268{,}435{,}456\) sheets. The arithmetic group is the same over
\(\Q(t_1,\ldots,t_{28})\) at \(\beta=1\), and over
\(\Q(\beta,t_1,\ldots,t_{28})\).
The ramification divisor and branch are rational. The latter has projective degree $28\cdot 2^{26}$ and dual defect one.
\end{theorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.62]
\foreach \j in {0,...,6}{
\pgfmathtruncatemacro{\imax}{6-\j}
\foreach \k in {0,...,\imax}{
\pgfmathtruncatemacro{\odd}{mod(\j,2)+mod(\k,2)}
\ifnum\odd=0 \fill[sea] (\j,\k) circle (.14);
\else \draw[deep,thick] (\j,\k) circle (.11);\fi}}
\draw[deep,->] (-.4,-.55)--(6.8,-.55) node[right] {$j$};
\draw[deep,->] (-.55,-.4)--(-.55,6.8) node[above] {$k$};
\draw[deep,thick,domain=-2.3:2.3,samples=60] plot({12+\x},{.5+\x*\x});
\draw[deep,->] (9,.5)--(15,.5) node[right] {$\gamma$};
\draw[deep,->] (12,.1)--(12,6.5) node[above] {$s$};
\draw[dashed,sea] (9.3,3)--(14.7,3);
\fill[sea] (10.419,3) circle (.14) (13.581,3) circle (.14);
\node[below] at (10.419,3) {$-v$};
\node[below] at (13.581,3) {$v$};
\end{tikzpicture}
\caption{The 28 positions of $X^{6-j-k}Y^jZ^k$. The ten solid positions are the squares of cubic monomials. For one general conormal the two critical points correspond to $\gamma=\pm v$ over $s=v^2$.}
\end{figure}
\subsection{The degree and the square discriminant}
Index each source coordinate by the exponent $m$ of its diagonal square in the target. These exponents run once through the sextic monomials, since the four parities separate the four summands. Give that coordinate weight $B-\|m\|^2$ for a sufficiently large integer $B$, and the corresponding target coordinate twice this weight. Strict concavity makes each cross term lighter than the square at its midpoint. The linear terms also have lower weight. Thus, over the target ring, the equations have relatively prime monic leading terms, the individual squares, using the source weights alone. The squarefree monomials are a free basis. The same argument applies to the pure quadratic map, whose zero fibre is supported at zero.

The arithmetic sign can be computed without extending constants. In the weighted filtration on this free algebra the associated graded equations are $x_i^2=t_i$. Reduction of a product never raises weight. The trace matrix entry on basis monomials of weights $u,v$ has weight at most $u+v$, with that graded part computed in the square algebra, by taking the diagonal of multiplication. The determinant there is
\[
                 (2^{28})^{2^{28}}\prod_i t_i^{2^{27}},
\]
since distinct squarefree monomials pair to zero. This is consequently the highest graded part of the trace discriminant. Once geometric monodromy is even, the discriminant is a square up to a constant over the ground field by unique factorization. Its highest part shows the constant is a square. This works over every characteristic-zero field of definition, and also after any linear perturbation for which the geometric group is even.

\section{Irreducibility of the Jacobian}
At $\beta=1$ write $P=\det(DF/2)$. At $A=0$ the eighteen positive columns span exactly the multiples of $X^4,Y^4,Z^4$ in degree six. On the quotient the remaining determinant is that of multiplication by $w$ from degree three to degree six in $S/(X^4,Y^4,Z^4)$. Under the perfect pairing into the coefficient of $X^3Y^3Z^3$ this is
\[
               \det\big([X^3Y^3Z^3]\,m_i m_j w\big)_{i,j=1}^{10}
\]
up to a nonzero scalar, for the ordered cubics $m_i$ below. It is the Hessian determinant of $[X^3Y^3Z^3]w^3/6$.

Here is a short absolute irreducibility certificate. Take the plane of $w$ spanned in that order by
\[
\begin{gathered}
 (1,0,0,0,0,0,1,0,0,1),\quad (0,2,3,5,1,7,0,11,13,0),\\
 (17,29,31,37,41,43,19,47,53,23).
\end{gathered}
\]
In the three plane variables the determinant has degree ten. Modulo 101 set each variable in turn to one. In each chart the reduced Gr\"obner basis of the determinant and its two affine derivatives is $\{1\}$. The included \texttt{check\_period.py} builds the matrix entry by entry and verifies these three equalities and the certificates below. Thus the special plane curve is geometrically smooth. Properness of the projective singular locus over $\mathbb Z_{(101)}$ gives smoothness in characteristic zero. By B\'ezout the plane curve is geometrically integral. Every nontrivial homogeneous factorization upstairs would restrict to one of the same degrees, proving the assertion at $A=0$.
\subsection{A content lemma that respects total degree}

\begin{lemma}\label{lem:content}
Let \(P(A,w)\in k[A_1,\ldots,A_N,w_1,\ldots,w_m]\), with
\(\deg_A P\le D\) over a characteristic-zero field. Suppose
\[
 f(t)=P(ta,b),\qquad g(t)=P(ta,c)
\]
are coprime and \(\deg f=D\). Then \(P\) has no nonconstant factor
in \(\overline k[A]\).
\end{lemma}

If \(P=C(A)Q(A,w)\) and \(\deg C=q>0\), degree additivity gives
\(\deg_AQ\le D-q\). Since \(f\) attains degree \(D\), the restricted
factor \(C(ta)\) must retain degree \(q\). It divides both \(f\) and \(g\),
contradicting coprimality, which is preserved by scalar extension.
This proves the lemma. The full-degree condition is what prevents a
multivariable factor from disappearing to a constant on the line.

Put \(\beta=1\) and \(P=\det(DF/2)\). Eighteen columns are affine in the
positive coordinates and ten are linear in \(w\), so
\[
 \deg_A P\le18,\qquad \deg_w P=10
 \quad\hbox{homogeneously}.                                \tag{3}
\]
Order the quadratic monomials as
\((X^2,XY,XZ,Y^2,YZ,Z^2)\), in each block, and the cubic monomials as
\[
 (X^3,X^2Y,X^2Z,XY^2,XYZ,XZ^2,Y^3,Y^2Z,YZ^2,Z^3).
\]
For the line test take
\[
\begin{split}
 a={}&(6,48,76,78,3,29,\ 66,42,62,38,56,82,\ 49,3,95,22,67,78),\\
 b={}&(48,49,51,14,84,93,75,88,63,70),\\
 c={}&(33,83,79,18,73,19,18,49,72,20).
\end{split}
\]
Both \(P(ta,b)\) and \(P(ta,c)\) have degree 18. Their coefficient
vectors, constant term first, reduce modulo 101 to
\begin{verbatim}
f: 93,71,69,14,38,94,92,96,45,36,23,39,27,81,20,20,76,50,20
g: 36,91,64,27,100,53,33,1,16,57,1,30,75,28,52,71,31,59,79
\end{verbatim}
The degree-17 vectors
\begin{verbatim}
u: 7,55,25,90,15,75,69,88,11,97,97,27,71,5,36,11,19,90
v: 10,4,69,13,51,46,20,28,96,54,21,63,68,49,14,42,94,91
\end{verbatim}
satisfy \(uf+vg=1\) modulo 101. The leading coefficients 20 and 79 are
nonzero. Hence the resultant over the integers is nonzero.

Evaluate at $t=0,\ldots,18$ and interpolate using (3). Lemma~\ref{lem:content} therefore
excludes every complex positive-only factor.

The plane calculation proves \(P(0,w)\) absolutely irreducible. In a
factorization of \(P\), factors can be chosen homogeneous in \(w\).
Every factor has nonzero specialization at \(A=0\). Thus precisely one
factor can have positive \(w\)-degree, and it occurs once. The remaining
factors would be positive-only; the new certificate excludes them.
Hence \(P\) itself is absolutely irreducible and reduced.

On the open where the three quartics $XZ A_1-X^4,XY A_2-Y^4,YZ A_3-Z^4$ form a regular sequence, their quotient has third Veronese algebra with Hilbert function $(1,10,10,1)$. Failure of strong Lefschetz there has codimension at least two in $A$. Indeed the middle multiplication is tested by $P(A,w)$ up to a nonzero factor, and the cubic top power is nonzero for general $w$ by polarization. A divisor of failures would give a common factor of all coefficients in $w$.

\subsection{An exact good conormal and all critical preimages}

For \(\lambda\in S_6^*\), define
\[
\begin{aligned}
 H_1(U,V)&=\lambda(XZUV),&
 H_2(U,V)&=\lambda(XYUV),&
 H_3(U,V)&=\lambda(YZUV),\\
 C(U,V)&=\lambda(UV).&&&
\end{aligned}
\]
The first three act on \(S_2\), and \(C\) acts on \(S_3\).
Stationarity of \(\lambda\circ F\) at \(\beta=1\) reads
\[
\begin{aligned}
 H_1A_1&=\lambda(X^4\,\cdot),&
 H_2A_2&=\lambda(Y^4\,\cdot),&
 H_3A_3&=\lambda(Z^4\,\cdot),&
 Cw&=0 .
\end{aligned}                                             \tag{4}
\]

Let \(\lambda\) be the sum of evaluations at the following nine rational
points in the chart \(Z=1\):
\[
 (1,1),(2,3),(3,7),(4,2),(5,5),(6,11),(7,4),(8,9),(9,6).
\]
The cubic evaluation matrix \(E\) has rank nine, and \(C=E^tE\) has rank
nine. Normalize its kernel cubic by its last coefficient, and solve the
three positive systems over \(\Q\). The resulting rational point reduces
modulo 101 to
\begin{verbatim}
A1: 87,100,71,76,55,49
A2: 94,7,24,54,41,52
A3: 27,39,75,2,84,90
w:  49,55,26,64,90,33,88,45,54,1
\end{verbatim}
All relevant denominators are units modulo 101. The positive determinants
are \(96,97,89\); the full differential has rank 27; and the conormal
second derivative on its normalized kernel is \(98\).
These modular nonvanishings certify an actual rational ordinary fold,
with invertible positive blocks and one-dimensional negative kernel.
The rational solution exists by the displayed ranks and linear equations over the rationals. The kernel of the differential is normalized by making its last entry one.

Let \(R\) be the irreducible ramification divisor and \(D=F(R)\).
Reducedness gives generic ramification index two. The good conormal
conditions hold on a nonempty open of \(R\); finiteness makes the image
of its complement lower-dimensional.

Take a general smooth \(y\in D\). Every critical preimage has the same
projective conormal \([\lambda]\), the annihilator of \(T_yD\).
The three invertible blocks in (4) force identical positive coordinates
at all these preimages. The negative block forces \(w=\gamma v\) for
one fixed cubic \(v\). Equality of target values gives
\[
 (\gamma^2-\gamma'^2)v^2=0.
\]
Since \(v\ne0\), the only possibilities are \(\gamma'=\pm\gamma\).
Both occur, and they are generically distinct. Therefore \(R\to D\)
has generic degree exactly two. This controls the entire critical
fibre over a general branch point.

\subsection{The signed group and the arithmetic upper bound}

The involution pairs the \(2^{28}\) sheets into \(s=2^{27}\) blocks.
Monodromy lies in the signed wreath product \((\mathbb Z/2)^s\rtimes S_s\).
The preceding paragraph makes a general branch meridian a block exchange
lifting to two paired transpositions. The fixed locus \(w=0\) has
codimension ten, so it supplies no additional divisorial inertia.

Meridians normally generate monodromy over the simply connected affine
target. The source is irreducible, hence the action is transitive.
Normalize sign choices along a spanning tree of the block graph; its
edges generate \(S_s\). A wholly balanced graph would preserve positive
and negative letters as two separate orbits, so transitivity requires
an unbalanced edge. Combining it with the corresponding positive exchange
flips exactly two signs. Conjugation supplies every even sign change.
All branch generators have even total sign. This proves (2).

The trace calculation in Section~1 now places the arithmetic
group in the alternating group on \(2s\) letters. Its intersection with
the signed wreath product is precisely \(W(D_s)\). Arithmetic monodromy
contains the computed geometric group, so equality follows. At
\(\beta=1\) the splitting field has no extra algebraic constants over \(\Q\).

For arbitrary \(\beta\ne0\), take \(q^{57}=\beta\) and substitute
\[
\begin{aligned}
 X&=X',&Y&=q^{-16}Y',&Z&=q^{-2}Z',\\
 A_1&=q^2A_1',&A_2&=q^9A_2',&A_3&=q^{10}A_3',&w&=qw'.
\end{aligned}
\]
The defining polynomial becomes \(F_\beta=q^2F_1\), with the induced
invertible coordinate changes on source and target. This transfers the
geometric theorem. The same square-discriminant upper bound proves the
arithmetic statement with \(\beta\) variable.

\section{Rational ramification, rational branch, and exact degree}\label{geom}

Let \(\Sigma\subset\PP(S_6^*)\) be the determinant hypersurface of \(C_\lambda\).
The incidence
\[
 \{([v],[\lambda]):\lambda(vS_3)=0\}
 \longrightarrow\PP(S_3)
\]
is a projective bundle with fibre \(\PP^{17}\), since multiplication
by a nonzero cubic is injective. It is rational. The rank-nine witness
shows that a general conormal has a unique kernel line, so the incidence
is birational to the rational 26-dimensional \(\Sigma\).

On its good open, (4) recovers \(A_i(\lambda)\) rationally.
Writing \(v(\lambda)\) for a normalized kernel cubic gives birational
parametrizations
\[
\begin{aligned}
 \Sigma\times\A^1&\dashrightarrow R,&
 ([\lambda],\gamma)&\longmapsto(A(\lambda),\gamma v(\lambda)),\\
 \Sigma\times\A^1&\dashrightarrow D,&
 ([\lambda],s)&\longmapsto F(A(\lambda),0)+s\,v(\lambda)^2 .
\end{aligned}                                             \tag{5}
\]
The inverse recovers the conormal from the differential or the smooth
branch, and then the scalar. Both \(R\) and \(D\) are rational.
For fixed \(\lambda\), the second formula is an affine line, giving
one-dimensional general Gauss fibres.

The homogeneous quadratic part \(Q\) of \(F\) is finite by Section~1, so \(Q^{-1}(0)=\{0\}\). Homogenization is a finite
morphism \(\overline F:\PP^{28}\to\PP^{28}\) with
\(\overline F^*\mathcal O(1)=\mathcal O(2)\).
The closure \(\overline R\) has degree 28, since its leading equation
is the nonzero \(\det DQ\). The hyperplane at infinity is a separate
ramification component, giving total ramification degree 29.
Because \(\overline R\to\overline D\) has generic degree two,
\[
 2\deg\overline D=2^{27}\deg\overline R,\qquad
 \boxed{\deg\overline D=28\cdot2^{26}=1{,}879{,}048{,}192.}   \tag{6}
\]
The projective conormal is
\([-\lambda(F(A(\lambda),0)):\lambda]\), depending only on
\([\lambda]\in\Sigma\). Its image has dimension 26, while
\(\dim\overline D=27\). The projective branch has dual defect one,
and its general Gauss fibre is a projective line.
Neither normality nor global smoothness of these hypersurfaces is asserted.

\begin{corollary}\label{open}
Replace the forcing by $-2L(A)$ for a linear map $L:S_2^3\to S_6$. The conclusions of Theorem~\ref{thm:m57} hold on a Zariski open set of $L$ containing the entire indicated family, including arithmetic equality over any characteristic-zero field of definition.
\end{corollary}
\begin{proof}
The degree of the Jacobian is fixed by the leading quadratic map. Geometric integrality of its homogenization is open, by the closed projective multiplication loci. Fix the conormal used above. In the stationary equations only the three right sides change, to the components of $L^*\lambda$. Invertibility still gives a unique $A$. Keeping the same normalized cubic, the rank and fold nonvanishings are open conditions on $L$. More generally one can use any conormal in the rank-nine open of $\Sigma$ and any nonzero multiple of its kernel vector. The union of these open tests contains all the scaled examples by the change of variables above. Over this union the proof of the two critical points, rationality, degree and geometric group applies verbatim. The square calculation in Section~1 is independent of $L$. The claims over arbitrary characteristic-zero fields follow by extension of algebraically closed constants from a finitely generated field of definition.
\end{proof}

\section{The cyclic interpretation}\label{physical}
For the triangle with vertices $(0,0),(1,0),(8,57)$ the interior points are exactly
\[
                      (1+j,1+8j+k),\qquad j,k\ge0,\quad j+k\le6 .
\]
They satisfy both strict edge inequalities, and the count is 28 by Pick's formula. Index these points by $X^{6-j-k}Y^jZ^k$. In the order-two determinant of \cite[\S3]{spectral} absorb the fixed wrap phases in the source coordinates. For the shift and diagonal involutions the determinant of $x_{00}I+x_{10}S+x_{01}T+x_{11}ST$ is $x_{00}^2-x_{10}^2-x_{01}^2+x_{11}^2$. After multiplying the two negative classes by fixed square roots of $-1$ the four interior sums are precisely $w^2,XZ A_1^2,XY A_2^2,YZ A_3^2$, by parity and the midpoint rule. The boundary vertices $(1,0),(8,57),(0,0)$ in this order of the $A$'s correspond formally to $X^7/Z,Y^7/X,Z^7/Y$. Their cross terms with the matching interiors give the three linear terms of (1), up to nonzero scalar factors. Their squares give fixed boundary outputs.

Scale $(X,Y,Z)$ by $(x,y,z)$. Multiply the three quadratics respectively by
\[
 (xz)^{-1/2},\quad(xy)^{-1/2},\quad(yz)^{-1/2}.
\] The three linear coefficients are multiplied by the square roots of $x^7/z,y^7/x,z^7/y$. The integer exponent matrix has determinant $342$, so over algebraically closed constants all nonzero triples are equivalent, with signs adjustable on each $A_i$. The Hamiltonian position $(1,1)$ is the $X^3$ coefficient of $w$ up to a fixed scalar.

For the coefficient extension \(E/K\), the only nontrivial proper
intermediate field is \(E^\tau\). Every nonzero observation odd under
\(\tau\) is primitive and has degree \(2^{28}\).
Representatives of its \(s=2^{27}\) opposite pairs are linearly independent
over the base coefficient field: their span is a nonzero quotient of
the irreducible signed standard representation of \(W(D_s)\), hence
has dimension \(s\). Any additive description using \(N\) fixed modes
and one common offset therefore requires \(N+1\ge s\).

The normalized energy is therefore primitive. Its arithmetic group after varying the boundary is still even, by the same square calculation after the fixed phase rescalings. Geometrically the group already occurs at a fixed boundary. Using the regular extension from labelled scalar targets to generic amplitudes \cite[\S\S14--15]{chains} and spectral completeness \cite[Theorem A]{spectral} gives \(2^{28}\) distinct generic energies
in the specified irreducible central block and the group (2).
The primitive-triangle conditions are
\[
 57>2(8-1),\qquad \gcd(57,8)=\gcd(57,7)=1.
\]
A complete additive full-sign or fixed-global-parity spectrum with
\(D\) distinct values and a common offset spans at most
\(\log_2D+2\) dimensions, even with dependent or repeated modes.
Indeed, choose \(q\) linearly independent mode values and fix the
remaining signs. Varying the chosen signs supplies at least \(2^q\)
distinct values in the full-sign case and \(2^{q-1}\) in the parity
case. Adding the offset increases the span by at most one.
Here the bound is 30, incompatible with \(2^{27}\).
Thus the dimension estimate yields generic
non-free-fermionicity in this precise complete-spectrum sense.
The field and group theorem for (1) is independent of that additional
physical interpretation.

In fact the offset cannot save a mode here. Subtracting each negative energy from its positive mate places every representative in the span of the modes alone. Thus at least $2^{27}$ modes are necessary even for containment in a sign list. This bound is sharp for containment. Choose one sign vector of length $s=2^{27}$ per representative, as the rows of the invertible matrix $\mathbf1\mathbf1^t-2I_s$, and solve for the modes. Their negatives give the other half. All these rows have the same parity since $s$ is even. This last construction permits additional levels.

\section{The branch components in every range}\label{allcycles}
We now use the general qubit calculation. This extension concerns a general fixed boundary. The argument in Sections~1--3 verifies the required geometry directly at every nonzero parameter of (1).

Take $p\ge2$, $M\ge 2p+3$. Let $I,B$ denote the interior and boundary lattice points of the triangle with vertices $(0,0),(1,0),(p+1,M)$. Set $g=|I|$. Give each point its colour in $(\mathbb Z/2)^2$. A missing colour occurs in $I$ but not in $B$. Let $h$ count missing colours and $t$ count those occurring just once in $I$. Let $U$ be the group of independent sign changes of the missing colours, of order $2^h$. Over $\C$ fix general boundary values and use the map on the $g$ interior coefficients
\[
                  F_i(x)=\sum_{j+k=2i}x_j x_k,\qquad i\in I,
\]
where the sum uses all ordered pairs from the triangle. Fixed target translations are immaterial. We take degrees of the closures in the ordinary projective compactification of the interior targets.

\begin{theorem}\label{range}
The ramification has a rational component $R_0$ of degree $g-t$ and the $t$ coordinate hyperplanes of the singletons, all with multiplicity one. Their images are distinct rational branch hypersurfaces. The data for each are
\[
\begin{array}{lccc}
\toprule
\text{Ramification}&\text{Generic degree onto image}&
 \text{Degree of image}&\text{Dual defect}\\\midrule
R_0&2^h&(g-t)2^{g-1-h}&h\\
\text{Each singleton}&2^{h-1}&2^{g-h}&h-1\\\bottomrule
\end{array}
\]
The ordered fibre square has the $2^h$ sign graphs and exactly one further component, also rational. Both this assertion and the table apply at $(p,M)=(2,5)$ with $h=t=1$ and $g=2$.
\end{theorem}

\begin{proof}
The quadratic part $Q$ is finite by the strictly concave weight argument of Section~1, applied to the lattice positions in $I$. In particular the full map is finite flat, and $\det DQ$ is nonzero. The companion results used here are the joint action of \cite[Theorem H and \S8]{chains}, including its realization with a general fixed boundary, and the two pencil tests of \cite[Theorem I and \S10]{chains}. We recall their precise role.

First take $(p,M)\ne(2,8)$. The joint action on $n=2^g/|U|$ copies of $U$ contains all permutations of the copies and the translations with sum zero. Here $n\ge 4$. A point stabilizer fixes its copy pointwise and is transitive on the complement by using a third copy to correct the sum. Thus just one component of the fibre square remains after removing the sign graphs. Flatness excludes any further components above special targets.

In the notation $F=Q+L+c$, write the ordered pair as $(m+v,m-v)$. Equality of images is equivalent to
\[
             DF_m v= DQ_v m+Lv=0 .
\]
For general $v$ this determines $m$ uniquely. These pairs lie off all sign graphs. Indeed the difference on a sign graph is supported in the changed colours. The interior points include $(1,2)$ of the represented colour $10$ since $M>2(p+1)$. This proves rationality of the residual component by dimension. This use of the difference variable extends the range-two construction of \cite[\S9]{odd}.

The tests give a reduced Jacobian after removing the singleton columns, with the following generic conormal ranks. At an ordinary point of the remaining divisor each block
\[
     H_c=(\lambda_{(i+j)/2})_{i,j\in I\text{ of colour }c}
\]
has corank one on missing colours and is invertible otherwise. At a singleton hyperplane the corresponding singleton block is instead invertible. Empty blocks are omitted. These open assertions on the total divisor with boundary parameters pass to general fixed boundary values on every component. Indeed all components in a general slice have dimension $g-1$ and a proper closed subset of an irreducible total divisor has general fibre of dimension at most $g-2$. Reducedness follows also by generic smoothness in characteristic zero. The total degree is $g$ from $\det DQ$. Thus the residual divisor has degree $g-t$ and is generically of corank one.

To see irreducibility after fixing the boundary, take any one component of this residual divisor. Over its corank-one open the equation $DF_m v=0$ defines a line bundle. Its general pair lies off the sign graphs, since a nonidentity sign taking $m+v$ to $m-v$ must fix $m$. Fixed loci are singleton hyperplanes or have codimension at least two. The line bundle has dimension $g$, so it is dense in the unique residual component of the fibre square. Its midpoint image recovers the chosen component. This proves uniqueness. Conversely the formula $m=-(DQ_v)^{-1}Lv$ is constant on scaling $v$, and at a general midpoint the kernel recovers $[v]$. Thus $R_0$ is birational to $\mathbb P^{g-1}$, equivariantly for $U$ acting by signs.

For the general conormal on a component the stationary equations fix the represented blocks and leave one free scalar per singular block. On a singleton divisor its own coordinate is zero. The resulting target varies affinely in the squares of the free scalars, with independent directions by finiteness. All such points are critical with the given conormal, and near a general point they lie on the same component. Conversely at a general smooth branch value every critical point has that conormal. The rank patterns distinguish the components and exactly one sign orbit lies above the value. This proves the second column. Each branch is birational to the quotient of the appropriate ramification component by $U$. The invariant field of a diagonal sign action on affine or projective coordinates is rational. On the dense torus it is generated by monomials from a basis of the sublattice of invariant exponents. This proves rationality on both types.

Homogenization gives a finite morphism pulling back a hyperplane to twice a hyperplane. The projection formula gives the third column. The projective tangent hyperplane has constant intercept along the displayed affine family because the free vectors are in the conormal kernels. The stationary equations bound the dimension of the Gauss fibre by the very same number of free scalars. This proves the last column.

At $(2,8)$ take the points $(1,1),(1,2),(2,5)$ with variables $u,x,v$. Up to translation the outputs are
\[
                  u^2+2a x,\quad x^2,\quad v^2+2b x
\]
for nonzero boundary constants $a,b$. The branch from $x=0$ is a plane and the other two images are parabolic cylinders. On the fibre square $x'=x$ gives just the sign graphs. For $x'=-x$ the differences of the other two squares determine $x$ and impose one nondegenerate split quadric in four variables, irreducible and rational. At $(2,5)$ the map after scaling and translation is $(x^2,u^2+2a x)$ with $a\ne0$. The same calculation gives a line, a parabola and the single rational residual component parametrized by $u,u'$. This proves the exceptions directly.
\end{proof}

\section{Arbitrary finite deck groups and exact field structure}

\subsection{The labelled block-exchange theorem}

For a finite group \(H\), put
\[
 K(H,s)=\ker\!\left(H^s\longrightarrow H_{\mathrm{ab}}\right),
 \qquad(h_1,\ldots,h_s)\longmapsto[h_1]\cdots[h_s].
\]
This is the established group construction and notation of Liedtke
\cite{liedtke}. Let \(H\wr S_s\) act on \(\Omega=\{1,\ldots,s\}\times H\)
by block permutations and left translations. An \(H\)-labelled exchange
\(t_{ij}(h)\) acts by
\[
 (i,x)\mapsto(j,hx),\qquad
 (j,x)\mapsto(i,h^{-1}x),
\]
fixing every other block.

\begin{theorem}\label{thm:nonabelian}
If \(s\ge3\), every transitive subgroup of \(H\wr S_s\) generated by such
exchanges equals
\[
 \boxed{K(H,s)\rtimes S_s,\qquad
 |K(H,s)\rtimes S_s|=\frac{|H|^s s!}{|H_{\mathrm{ab}}|}.}     \tag{7}
\]
\end{theorem}

Normalize labels along a spanning tree of the connected block graph.
The tree exchanges become pure transpositions and generate \(S_s\).
Multiplying a labelled exchange by its pure counterpart gives
\(D_{ij}(h)\), supported at \(i,j\), with entries \(h,h^{-1}\).
The normalized labels generate \(H\), since otherwise their right
cosets would split the full action into separate orbits.

For three distinct coordinates,
\[
 [D_{ij}(h),D_{ik}(l)]
\]
is supported only at \(i\), with entry \([h,l]\).
Coordinate projections are surjective to \(H\); conjugation therefore
generates the full commutator subgroup at every coordinate. Thus the
generated base group contains \([H,H]^s\). After abelianization, the
label differences generate exactly the kernel of the total-product map.
This proves the reverse inclusion in (7); the forward inclusion holds
for every generator.

The third coordinate is essential for arbitrary nonabelian \(H\).
For \(H=S_3,s=2\), labels \(1,(12),(23)\) generate
\(\operatorname{diag}(S_3)\times C_2\), transitive on 12 letters and
of order 12. The proposed full kernel group would have order 36.
 The two-block conclusion
does hold for abelian \(H\).

\subsection{Geometric realization}

Let \(B\) be a simply connected smooth complex variety, \(p:Z\to B\)
finite of degree \(s\ge3\), with \(Z\) normal and irreducible. Let
\(q:X\to Z\) be an \(H\)-quotient, with \(X\) irreducible, and assume it
is an \(H\)-torsor outside codimension at least two. Suppose a general
point of each branch divisor of \(p\) has exactly one ramified preimage,
which is smooth with ramification index two.

Then the geometric monodromy of \(pq\) is (7). A generic fibre is a
union of \(H\)-torsors, so monodromy lies in the wreath product.
A general branch meridian is exactly one labelled block exchange.
Killing these meridians extends the resulting cover across divisors
by purity and across the discarded codimension-two subset; simple
connectedness makes that cover trivial. Hence the meridians normally
generate. Irreducibility supplies transitivity, and
Theorem~\ref{thm:nonabelian} applies.

\subsection{Every intermediate field and every primitive observation}\label{fields}

Let \(E/K\) be the degree \(s|H|\) source extension with this natural monodromy action, with $s\ge3$.

\begin{theorem}
Every intermediate field strictly above \(K\) is
\[
 E^J\quad\text{for a unique subgroup }J\le H.
\]
Consequently
\[
 [E^J:K]=s[H:J],\qquad \operatorname{Aut}_K(E)=H.             \tag{8}
\]
If \(C=\operatorname{core}_H(J)\), its normal-closure group is
\[
 K(H/C,s)\rtimes S_s.
\]
Every \(z\in E\setminus K\) satisfies
\[
 K(z)=E^{\operatorname{Stab}_H(z)}.                         \tag{9}
\]
\end{theorem}

Fix \(\alpha=(1,1)\). Its stabilizer fixes every point of the first
block and is transitive outside it: a multiplier at an outside coordinate
can be compensated at a third coordinate. Thus the stabilizer orbits
are \(|H|\) singletons and one orbit of size \((s-1)|H|\).
A proper block of imprimitivity containing \(\alpha\) cannot meet that
outside orbit, since it would contain more than half of \(\Omega\).
Inside the first block, imprimitivity blocks for the regular \(H\)-action
are exactly subgroups \(J\). The Galois correspondence proves (8),
and its observation version proves (9). The centralizer is exactly
the visible right \(H\)-action, giving the automorphism assertion.

For the normal-closure formula, pass to \(H/C\).
The map \(K(H,s)\to K(H/C,s)\) is surjective: lift a target tuple and
cancel its total abelianized error in one coordinate using an element
of \(C\). Its permutation kernel is the appropriate intersection with
\(C^s\).

The generic ordered fibre product has exactly \(|H|+1\) components:
the \(|H|\) deck graphs and one residual component. In a finite flat map over an integral base every component of the fibre product dominates the base, by going down. Hence there are no further components.

\begin{corollary}
For the sextic maps of Theorem~\ref{thm:m57} and Corollary~\ref{open} the residual component is rational.
\end{corollary}
\begin{proof}
Write two points as $m+d,m-d$. Equality of their values is exactly $DF_m d=0$ since the map is quadratic. Over the rank-27 open of the rational divisor $R$ this is a line bundle. Off its zero section the pair is distinct, and over $w(m)\ne0$ it is outside the involution graph, whose midpoint has vanishing cubic. This gives an irreducible family of dimension $27+1=28$ in the residual component. Since the component has that same dimension and the pair recovers $m,d$, the parametrization is birational.
\end{proof}

\subsection*{Question}
For which $e\ge2$ do the same irreducibility and two-point critical fibre assertions hold with $A_i\in S_{e-1}$, $w\in S_e$ and the fourth powers replaced by $(e+1)$st powers? The middle multiplication and the possible common factor in the positive coordinates are separate conditions.
\section*{Acknowledgment}
AI assistance contributed to the mathematical analysis, drafting and revision of this paper.

\end{document}